\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\ep}{\varepsilon}

\allowdisplaybreaks[1]
\title[Lucas weights at quadratic arguments]{Lucas weights at quadratic arguments and three moments of truncated elliptic periods}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Lucas weights at quadratic arguments and three moments of truncated elliptic periods},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
Three moments determine all polynomially weighted truncated elliptic periods modulo the cube of a prime at ordinary complex multiplication points admitting a return isogeny from the Frobenius conjugate. We apply this formula to twelve quadratic arguments of central binomial cubes, including arguments interchanged by Frobenius. A marked point of order three determines the signs of two further evaluations modulo the square of the prime. We normalize the projective comparison on the full unramified locus and obtain the congruences in Z.-W.~Sun's Conjectures 85--97. The complex multiplications are certified by exact polynomial identities of degrees up to 58.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{intro}
For a Lucas sequence, Binet's formula replaces a binomial sum by the difference of two truncated periods. When Frobenius exchanges the two arguments, a point count on either curve over its field of definition yields a two-step trace. The desired answer depends on the first step. Even its sign can affect the resulting congruence.

Our applications are Conjectures 85--97 in Z.-W.~Sun's 2019 list \cite[pp.~72--80]{sun}, including the earlier Fibonacci question in \cite[Conjecture~4.3]{cant}. Sun's two-binomial theorem \cite[Theorem~1.6]{prod} gives companion cancellations in the two congruence classes modulo three, as recorded in Remark 85 of \cite{sun}. We retain the nonzero terms and the first moments. Mao and Pan \cite{mp} obtain related Pell cancellations with weight $\binom{p-1}k\binom{2k}k^2/8^k$. Our Pell weights use a cube and multiples of the index. For central binomial cubes the modular evaluations of Z.-H.~Sun and Ye \cite{beukers} provide related results at rational parameters. The quadratic arguments below require identifying a return isogeny and, in one case, a quartic character.

We revisit the projective comparison in \cite[Lemmas~6.3, 6.4 and 8.6]{digit}. The rational-function construction of complex multiplications and the first-column calculation in \cite[\S\S12.2--12.3]{apery} are important antecedents. The passage between distinct endpoints is related to the quartic comparison in \cite{fricke}. Here we give the normalization and the moment formulas for two other signatures. The extra term in the second moment comes from the square of the complementary eigenline. We include the computations for the quadratic parameters, with a single exact construction of the isogenies. We make no priority claim for individual congruences.

\subsection*{Notation and main results}
Let $d=2$ or $3$ and set $N_2=64$, $N_3=108$. Define
\[
 g_2(k)=\binom{2k}k^3,\qquad
 g_3(k)=\binom{2k}k^2\binom{3k}k,\qquad
 S_j(z)=\sum_{k=0}^{p-1} k^j g_d(k)(z/N_d)^k\quad(0\le j\le2),
\]
where $0^0=1$. For the general result let $p>7$ be prime and work in a finite unramified extension of $\Q_p$, enlarged if necessary, with arithmetic Frobenius $\sigma$. Write $z=4t(1-t)$, $h=2t-1$, $R=h^\sigma/h$ and assume $z$ and $1-z$ are units with $t$ integral. In the following families take $\eta=dx/y$ and $\theta=z\,d/dz$.
\[
 \mathcal E_{2,t}\colon y^2=x(x-1)(x-t),\qquad
 \mathcal E_{3,t}\colon y^2=x^3+(x+t/27)^2/4.
\]
Suppose the fibre has complex multiplication (CM) by an order in an imaginary quadratic field, with the endomorphisms defined over the extension and $p$ unramified in the CM field. Set $\chi=1$ for split and $-1$ for inert primes in that field. In de Rham cohomology let $\nu=\nabla_\theta\eta-\ell\eta$ be on the other CM line. This specifies $\ell$ uniquely since $\eta,\nabla_\theta\eta$ are independent. Assume $\ell$ integral. Put
\[
 G_1=\frac{z}{2(1-z)},\quad G_0=\frac{(d-1)z}{4d^2(1-z)},\quad
 A_0=2\ell^2+2G_1\ell+2G_0,\quad B_0=4\ell+2G_1 .
\]
A superscript $\sigma$ acts on the whole coefficient, including its parameter.

\begin{introtheorem}[Three moments]\label{A}
Under these hypotheses, for $d\in\{2,3\}$,
\begin{equation}\label{affine}
 S_1\equiv2\ell S_0-2\chi pR\ell^\sigma\pmod{p^3}.
\end{equation}
If $\chi=-1$, then $S_0\equiv0\pmod{p^2}$ and $S_1\equiv0\pmod p$.
If $\chi=1$, suppose $\psi\colon\mathcal E_{d,t^\sigma}\to\mathcal E_{d,t}$ is an isogeny of degree $m$ prime to $p$ with $\psi^*\eta=c_*\eta^\sigma$. Let $\lambda$ be the unit root of the characteristic polynomial of the reduction of $\psi$ composed after relative Frobenius. Put $M=c_*^2\lambda^2/m^2$. Then
\begin{align}
 S_0 &\equiv M \pmod{p^3},\label{ordinary}\\
 S_2 &\equiv A_0 M-B_0pR\ell^\sigma+
   \frac{p^2R^2}{M}(B_0\ell-A_0)^\sigma\pmod{p^3}.\label{second}
\end{align}
\end{introtheorem}
The proof ends in \hyperref[cmproof]{Section~\ref*{cmproof}}. The isogeny in this statement may connect distinct lifts and need not be an endomorphism. We write $S_j$ for the same sum at arbitrary $j\ge0$ and put $P_d(X)=(X+1/2)(X+1/d)(X+1-1/d)$.

\begin{introcorollary}[Arbitrary weights]\label{poly}
Under the split hypotheses of Theorem~\ref{A}, every polynomial weight with integral coefficients is determined modulo $p^3$ by \eqref{affine}--\eqref{second}. For each $r\ge0$ one has
\begin{equation}\label{poly3}
 (1-z)S_{r+3}\equiv z\sum_{j=0}^{r+2}
 \bigl([X^j](X+1)^r P_d(X)\bigr)S_j\pmod{p^3}.
\end{equation}
\end{introcorollary}
We prove the recurrence in \hyperref[cmproof]{Section~\ref*{cmproof}}. The degree of the weight is unrestricted, even when it is larger than the prime.

Let $u_j=u_j(A,B)$ and $v_j=v_j(A,B)$ have initial pairs $(0,1)$ and $(2,A)$ and recurrence $w_{j+2}=Aw_{j+1}-Bw_j$. Define the four outputs
\begin{equation}\label{outputs}
 (U,V,U_1,V_1)=\sum_{k=0}^{p-1}\frac{b_k}{b^k}
    (u_{rk},v_{rk},ku_{rk},kv_{rk}).
\end{equation}
In the next result $b_k=\binom{2k}k\binom{3k}k$, $r=1$. All its congruences are modulo $p^2$. In a row with parameter $d_0$ take $p>5$ if $d_0=5$ and $p>3$ if $d_0=2$.

\begin{introtheorem}[The two-binomial sums]\label{B}
Use $(A,B,b)=(1,-1,27)$ for $d_0=5$ or $(4,2,108)$ for $d_0=2$.
For $p=x^2+3d_0y^2$, $x\equiv1\bmod3$, write $L=2x-p/x$. Then
\[
\begin{array}{c|c|c|c}
d_0 & V & U_1 & \text{affine sum}\\ \hline
5&4x-p/x&-2L/15& 3V_1+2V\equiv4x\\
2&4x-p/x&L/6&3V_1-V\equiv-2x
\end{array}
\]
For $p=3a_0^2+d_0b_0^2$, $b_0\equiv1\bmod3$, one has
\[
\begin{array}{c|c|c|c}
d_0& U & U_1&V_1\\ \hline
5&p/(5b_0)-4b_0&4b_0/3&4b_0/3\\
2&2b_0-p/(4b_0)&b_0/3&4b_0/3
\end{array}
\]
\end{introtheorem}
Here and below the entries of a residue table stand for congruences. The sign proof for this theorem is in \hyperref[three]{Section~\ref*{three}}.

For the binomial cubes take $b_k=g_2(k)$ in \eqref{outputs}. Set $D^2=A^2-4B$, $a=(A+D)/2$, $z=64a^r/b$. A bar on a quadratic argument changes $D$ to $-D$. We use the following parameters. The label in the first column refers to \cite{sun}. The integer $n$ specifies the CM endomorphism and the last column lists the odd prime divisors of the norm of $1-z$.
\begin{equation}\label{cases}
\begin{array}{c|rrrr|r|l|l}
 &A&B&r&b& n&\ell&\text{primes}\\\hline
86&1&-1&6&64&5&-1/8-D/40&\emptyset\\
87&1&-1&12&-64&10&-1/8-D/30&3\\
88&1&-1&24&64&25&-1/8-D/24&3,5\\
89&2&-1&3&-8&2&-1/7-D/56&7\\
90&2&-1&4&-64&6&-1/8-D/48&3\\
91&2&-1&12&-64&22&-1/8-17D/528&3,11\\
92&3&-1&6&64&13&-1/8-7D/312&3\\
93&5&-1&12&-64&58&-1/8-37D/1914&3,11\\
94&12&-1&6&64&37&-1/8-101D/12432&3,7\\
95&10&1&4&-64&18&-1/8-D/112&7\\
96&5&8&4&-4096&7&-1/8-D/168&3\\
97&16&1&3&-1&7&-8/57-2D/399&3,19
\end{array}
\end{equation}

\begin{introcorollary}[Central binomial cubes]\label{C}
Let $p$ be odd, excluding $5$ in rows 86--88 and $3$ in row 97. Use \eqref{cases} and put $e=\leg{-1}p$, $\chi=\leg{-n}p$. Congruences without an explicit modulus in this corollary are modulo $p^2$.

If $\chi=-1$, then
\[
 U\equiv V\equiv0.
\]
In rows 86 and 88 also $U_1\equiv0\bmod p$, and in row 88 with $p>3$ also $V_1\equiv0\bmod p$. Both moments vanish modulo $p$ in row 96 for $p>3$ and row 97 for $p\ne19$. In row 89,
\[
 14U_1\equiv-p(16+15e),\qquad 21V_1+4V\equiv12p(5+6e).
\]
In row 96 one also has $U\equiv0$ at $p=7$.

For the following evaluations take $\chi=1$ and use the displayed integer representations of $p$. Call a row fixed if $\leg{D^2}p=1$ and switched if $\leg{D^2}p=-1$. Put $L=4x^2-2p$ for each representation used.

\smallskip\noindent
{\rm (a)} For rows $86,88,92,94$ with $p=x^2+ny^2$,
\[
 U\equiv0\pmod{p^3},\qquad V\equiv 2(-1)^yL .
\]
In row 86, $10U_1\equiv(-1)^y(p-L)$. In row 88,
$6U_1\equiv 2V_1\equiv(-1)^y(p-L)$. In switched row 88 with $p=x^2+4y^2$,
\[
 (U,V)\equiv(-144,322)L,\qquad
 (3U_1,V_1)\equiv(110,-82)x^2\pmod p.
\]

\smallskip\noindent
{\rm (b)} For fixed rows $87,90,91,93,95$ with $p=x^2+ny^2$ (use $p=x^2+2y^2$ for row 95),
\[
 U\equiv0\pmod{p^3},\qquad V\equiv2eL .
\]
For the first four of these rows, when switched with $p=2x^2+(n/2)y^2$,
\[
 (U,V)\equiv e(4x^2-p)
 \begin{cases}
 (16,-36)&87,\\
 (-4,12)&90,\\
 (-140,396)&91,\\
 (7280,-39204)&93.
 \end{cases}
\]
In switched row 95 with $p=x^2+2y^2$ one has
$(U,V)\equiv e(2x^2-p)(-20,196)$.

\smallskip\noindent
{\rm (c)} In row 89 with $p=x^2+2y^2$,
\[
 V\equiv 2(2-e)L,\qquad
 (U,14U_1)\equiv
 \begin{cases}
 (0,p-L)&e=1,\\
 (-2L,20x^2+21p)&e=-1.
 \end{cases}
\]
If $e=1$, then $U\equiv0$ and $7V_1+2V\equiv4p$ modulo $p^3$.
If $e=-1$, then
\[
 21V_1+4V\equiv-132p,\qquad 28U_1+5U\equiv62p\pmod{p^3}.
\]

\smallskip\noindent
{\rm (d)} In rows 96 and 97 with $p=x^2+7y^2$,
\[
\begin{array}{c|cc|cc}
 &U&V&U_1&V_1\\\hline
96&0&2L&(p-L)/42&(p-L)/2\\
97,\ e=1&0&2L&8(p-L)/399&32(p-L)/57\\
97,\ e=-1&16L&-254L&
 -8(3492x^2+4535p)/3591&32(660x^2+857p)/171
\end{array}
\]
Every zero in this last table holds modulo $p^3$.
\end{introcorollary}

The proof occupies \hyperref[cubes]{Sections~\ref*{cubes}--\ref*{equalj}} with the finite exceptions in \hyperref[small]{Section~\ref*{small}}. Part (b) includes the cancellation for $p\equiv11,19\bmod40$ in row 87. Sun asks for this cancellation only at $1,9\bmod40$.

\section{Proof strategy and dependencies}
We first normalize the geometric comparison by its trace. This removes the scalar ambiguity before the two arguments are separated. In the ordinary case a return isogeny gives the holomorphic entry, while the cup product determines the other two entries. The arithmetic of the individual curves enters through the CM endomorphism and the choice of the differential. The marked point in signature three and quartic reciprocity in row 88 resolve two sign choices lost on taking traces.
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},box/.style={draw,rounded corners=2pt,inner sep=4pt,text width=37mm},main/.style={box,thick,fill=gray!10},ext/.style={box,dashed,draw=citeblue},arr/.style={-{Stealth[length=2.1mm]},semithick}]
\node[ext] (p) at (0,0) {Direct image, uniqueness\\\cite{etesse84,ked84}};
\node[box] (h) at (5,0) {Hasse polynomial\\Lemma~\ref{hasse}};
\node[ext] (d) at (10,0) {CM specialization\\\cite{silver,silver2}};
\node[box] (f) at (2.5,-1.45) {First column\\Proposition~\ref{first}};
\node[box] (l) at (7.5,-1.45) {Eigenlines and norm\\Section~\ref{cmproof}};
\node[main] (a) at (5,-2.9) {Theorem~\ref{A}};
\node[ext] (v) at (0,-2.9) {Kernel sum \cite{velu}\\Construction \cite{apery}};
\node[box] (cert) at (0,-4.35) {CM certificates\\Lemma~\ref{cert}};
\node[main] (poly) at (10,-2.9) {Corollary~\ref{poly}};
\node[box] (step) at (5,-4.35) {Moments \eqref{affine}, \eqref{ordinary}\\and Binet's identity};
\node[ext] (qr) at (10,-4.35) {Quartic reciprocity\\\cite[Chap.~9]{ireland}};
\node[box] (three) at (0,-5.8) {Marked point\\Section~\ref{three}};
\node[box] (cub) at (10,-5.8) {Return isogenies\\Sections~\ref{cubes}--\ref{equalj}};
\node[box] (exc) at (5,-5.8) {Finite exceptions\\Section~\ref{small}};
\node[main] (b) at (0,-7.25) {Theorem~\ref{B}};
\node[main] (c) at (10,-7.25) {Corollary~\ref{C}};
\draw[arr](p)--(f);\draw[arr](h)--(f);\draw[arr](d)--(l);
\draw[arr](f)--(a);\draw[arr](l)--(a);\draw[arr](v)--(cert);
\draw[arr](a)--(poly);\draw[arr](cert)--(step);\draw[arr](a)--(step);\draw[arr](qr)--(cub);
\draw[arr](step)--(three);\draw[arr](step)--(cub);
\draw[arr](three)--(b);\draw[arr](cub)--(c);
\draw[arr](exc)--(b);\draw[arr](exc)--(c);
\end{tikzpicture}
\end{center}
Dashed boxes mark external inputs. Thin boxes are internal steps, and shaded boxes are the principal results. The quartic sign in Section~\ref{quartic} uses Gaussian reciprocity \cite[Chap.~9]{ireland}. The next section constructs the digit matrix and verifies the hypotheses of the two geometric inputs, including the change of lift on the conjugate sheet.

\section{Two forms of the first column}\label{firstcol}
Let $m_0=(p-1)/2$ and, in characteristic zero, set
\[
 f_2(t)=\sum_{k<p}\binom{2k}k^2(t/16)^k,\qquad
 f_3(t)=\sum_{k<p}\binom{2k}k\binom{3k}k(t/27)^k.
\]
We take the Hasse invariant in the differential $dx/y$. In these cubic models it is the coefficient of $x^{p-1}$ in the $m_0$th power of the cubic, by the Cartier formula \cite[Chap.~V]{silver}. To see the scalar directly, use the cover by the preimages under $x$ of the two affine charts of the projective line. If $y^2=G(x)$, the corresponding coordinate rings have respective free bases $(1,y)$ over $\F[x]$ and $(1,y/x^2)$ over $\F[x^{-1}]$, with $\F$ the residue field. On the overlap the only surviving class in the \v Cech quotient is $y/x$. Its residue pairing with $dx/y$ is the same on either fibre, since their product as a function times a differential is $dx/x$. Relative Frobenius pulls this class back from the conjugate to $yG(x)^{m_0}/x^p$. The surviving coefficient is $[x^{p-1}]G(x)^{m_0}$, as claimed.

\begin{lemma}\label{hasse}
For $d=2,3$ and $p>3$ there is a polynomial congruence
\[
 S_0(4t(1-t))\equiv f_d(t)^2\pmod{p^2}.
\]
The two Hasse invariants are respectively $(-1)^{m_0}f_2(t)$ and $f_3(t)$ in characteristic $p$.
\end{lemma}
\begin{proof}
The infinite series extending $f_d$ has coefficient
$(1/d)_k(1-1/d)_k/(k!)^2$, with $(a)_k=\prod_{j=0}^{k-1}(a+j)$.
It solves
\[
 t(1-t)y''+(1-2t)y'-\frac{d-1}{d^2}y=0
\]
by comparing consecutive coefficients. Changing variable to $z=4t(1-t)$ gives $\theta^2y=G_1\theta y+G_0y$. With $u=y^2$ one obtains
$\theta^2u=2(\theta y)^2+G_1\theta u+2G_0u$.
Differentiating once and replacing $\theta^2 y$ and $(\theta y)^2$ gives
\[
 \theta^3u=z(\theta+1/2)(\theta+1/d)(\theta+1-1/d)u.
\]
Because $u(0)=1$, the recurrence determines the infinite series extending $S_0$. This is the needed Clausen identity.

The coefficients of $f_d$ for $0\le k<p$ have valuations
$\mathbf1_{dk>p}+\mathbf1_{dk>(d-1)p}$, by counting multiples of $p$ in the factorials. For $i+j\ge p$, either one index exceeds $(d-1)p/d$, or both exceed $p/d$. Thus terms of degree at least $p$ in $f_d^2$ vanish modulo $p^2$. A term of degree at least $p$ after substituting $z=4t(1-t)$ into $S_0$ requires $k>m_0$, and its extra factor $\binom{2k}k$ contributes another $p$. All lower coefficients agree by the formal identity.

For $d=2$, expansion of $x^{m_0}(x-1)^{m_0}(x-t)^{m_0}$ gives $(-1)^{m_0}\sum_{k=0}^{m_0}\binom{m_0}k^2t^k$. Reduce $m_0$ to $-1/2$ modulo $p$. For $d=3$, the coefficient of $(t/27)^k$ in the Hasse invariant is
$4^{k-m_0}\binom{m_0}k\binom{2m_0-2k}k$ for $3k\le p-1$, and zero thereafter. Use
$\binom{-1/2}k=(-1)^k\binom{2k}k/4^k$ and $\binom{-1-2k}k=(-1)^k\binom{3k}k$ for the nonzero range. These are precisely the claimed polynomials.
\end{proof}

\subsection*{The analytic matrix and the geometric map}
We verify the comparison in our normalization, following
\cite[\S\S2, 4, 6]{digit}. In this subsection $p>7$.
Write $g_k=g_d(k)$, $N=N_d$, and let $w=z/N$ vary.
Use $H(X)=(X+1/2)(X+1/d)(X+1-1/d)$ and
$g_k=\prod_i(ik)!^{b_i}$, where $(b_1,b_2,b_3)$ is $(-6,3,0)$ or $(-5,1,1)$ respectively.
Thus $\sum i b_i=0$, only $b_1$ is negative, and
$(k+1)^3g_{k+1}=N H(k)g_k$.

\smallskip\noindent\emph{Digit estimates.}
Write $L_s(X)$ for the polynomial with values
$\sum_{j=0}^{n-1}j^s$ at $X=n$ and $h_s=\sum_{a=1}^{p-1}a^{-s}$.
For $0\le r<p$ put
\begin{align*}
 \Lambda(X)&=\sum_i b_i\sum_{s\ge1}
    \frac{(-1)^{s-1}p^s h_s}{s} L_s(iX),\\
 \Phi_r(X)&=\exp(\Lambda(X))g_r
    \prod_i\prod_{a=1}^{ir}(1+ipX/a)^{b_i}.
\end{align*}
For every integer $n\ge0$ these formulas give
$\Phi_r(n)=g_{pn+r}/g_n$. Indeed, removing multiples of $p$ from the
complete blocks leaves products of $1+pj/a$ for $1\le a<p$,
$0\le j<in$. The factorial and $p$-power constants cancel by balance.
Taking logarithms gives $\Lambda$. The last $ir$ terms then give
the finite products. In particular $\Phi_r(0)=g_r$ and
$\Phi_0'(0)=0$, the latter by balance in each linear coefficient.

The expansion of $j^s$ in falling factorials has integral coefficients.
Summing the term of order $i$ gives the falling factorial of order
$i+1$ divided by $i+1$. Thus the valuation of each coefficient in
the $s$-summand is at least
$s-v_p(s)-\lfloor\log_p(s+1)\rfloor+v_p(h_s)$.
Here $h_2\equiv0\bmod p$ by summing powers in the residue field
and $2h_1\equiv-ph_2\bmod p^2$ by reflection. The bound is at
least $3$ and at least $2(s+1)/3$ for every $s\ge1$. For $3\le s<10$
this is immediate. For $s\ge10$ use
$2\log_{11}(s+1)\le(s-2)/3$.
The degree is at most $s+1$ and the constant vanishes.
In degree $j>0$ only powers $\Lambda^n$ with $n\le j$ enter the exponential.
Division by $n!$ costs at most $n/(p-1)$ digits, so each coefficient
of positive degree $j$ in the exponential has valuation at least
$\max(3,j/2)$. The factors with $p\mid a$ occur only with positive
exponents. Their product is integral of degree $v_p(g_r)$ since
$ir<p^2$. The other factors contribute valuation at least their
degree. Hence
\[
 v_p([X^j]\Phi_r)\ \ge\ \max\{\min(j,3),j/2\}.
\]
This bound also holds after multiplication by $(pX+r)^a$ for
any integer $a\ge0$.

\smallskip\noindent\emph{Remainders and horizontality.}
On polynomial weights put
\[
 K_w f=X^3f(X)-NwH(X)f(X+1),\qquad
 T_w f=\sum_{r=0}^{p-1}w^r\Phi_r(X)f(pX+r).
\]
Subtracting multiples of $K_w X^j$ in descending order leaves a
unique quadratic remainder $R_w f$ with row coordinates in
$1,X,X^2$. The pivot is $1-Nw$, so for a unit pivot this reduction
is bounded on the Gauss norm and extends to restricted power series.
The consecutive coefficient recurrence gives
\[
 T_wK_w f=p^3K_{w^p}\big(\Phi_0(X) f(pX)\big).
\]
Indeed consecutive digits cancel, leaving the terms at $0,p$.
At $X=n$ the last term uses
$g_{p(n+1)}/g_n=\Phi_0(n+1)N H(n)/(n+1)^3$.
The equality on integers suffices by the identity theorem for power series.
Consequently the matrix $F(w)$ with rows $R_{w^p}T_w X^j$,
$j=0,1,2$, intertwines the remainders.

Write $\theta=w\,d/dw$ and let $A(z)$ denote the companion matrix
\[
 A(z)=\begin{pmatrix}0&1&0\\0&0&1\\
 \frac{c z}{2(1-z)} & \frac{(1/2+c)z}{1-z}&\frac{3z}{2(1-z)}
 \end{pmatrix},\qquad c=\frac{d-1}{d^2}.
\]
The operator $\theta+X$ commutes with $K_w$ and acts on a remainder
row $v$ by $\theta v+vA(Nw)$. Also
$(\theta+pX)T_w=T_w(\theta+X)$ by differentiating each summand.
Thus
\[
 \theta F=A(Nw)F-pFA(Nw^p).
\]
For the analytic justification, $r_j(s)=R_s X^j$ satisfies
$r_{j+1}=\theta_s r_j+r_j A(Ns)$ with $r_0=(1,0,0)$. Its denominator
can be taken to be $(1-Ns)^j$ with integral numerator of degree
at most $j$. On $|w|_p\le p^\epsilon$, $|1-Nw|_p\ge p^{-\epsilon}$
with $0<4p\epsilon<1$, one has $|1-Nw^p|_p=|1-Nw|_p^p$ by
subtracting $(1-Nw)^p$ and bounding the difference by
$p^{-1+p\epsilon}$. Thus $\|r_j(w^p)\|\le p^{2p\epsilon j}$.
The $j$th summand of each reduced digit series has norm at most
$p^{(p-1)\epsilon+(2p\epsilon-1/2)j}$.
It follows that the matrix is analytic on this strict neighborhood,
with termwise differentiation on smaller ones.
At zero $F$ is triangular with diagonal $1,p,p^2$.
Taking traces in the differential equation near zero and continuing
on the connected rational domain gives
\[
 (\det F(w))^2=p^6\left(\frac{1-Nw^p}{1-Nw}\right)^3,
\]
since $\operatorname{tr}A(z)=3z/(2(1-z))$. In particular the inverse
is overconvergent too.

\smallskip\noindent\emph{One scalar on the entire parameter line.}
Write $4t(1-t)=Nw$ and $\eta=dx/y$ on the indicated curve.

In the cyclic basis $e_j=\nabla_\theta^j\eta^2$ the connection
matrix is $A(z)$. Here is a direct check. With $y^2=f(x,t)$ and
$\mathcal G=t(1-t)\partial_t^2+(1-2t)\partial_t-(d-1)/d^2$,
the identity
\[
 \mathcal G\eta=\tfrac12\,d_x(B/y^3)
\]
holds at fixed $x$, with
 $B=x^2(x-1)^2$ for signature two and for signature three
\[
 13122B=t(9-2t)x+27(4t+9)x^2+3888x^3+11664x^4.
\]
Indeed multiplication by $4f^{5/2}$ reduces the check to
$t(1-t)(3f_t^2-2ff_{tt})-2(1-2t)ff_t-4(d-1)f^2/d^2
=2f B_x-3B f_x$. This equality of second-kind differentials gives
the cohomological equation. The two rank-two exponents at $0,1$
are $0,0$ and those at infinity are $1/d,1-1/d$.
The Wronskian is a nonzero constant divided by $t(1-t)$,
so the local monodromies at zero and one are nontrivial unipotents.
Their invariant lines differ since the monodromy at infinity has
no eigenvalue one. Their Zariski closure contains both opposite
unipotent groups and hence $\mathrm{SL}_2$. The Gauss module
and its symmetric square are therefore absolutely irreducible.
This argument descends to the rational differential modules over
$\mathbb Q_p(t)$ since a rational invariant subspace, given by finitely
many coefficients, would give one over $\mathbb C$ by embedding
the field generated by these coefficients. Thus the map sending
the cyclic generator of the Gauss module to the nonzero class
$\eta$ is an isomorphism. It is generically so by irreducibility,
and a horizontal map of equal ranks has locally constant rank at
ordinary points by its determinant equation.
In $z$ coordinates $\nabla_\theta^2\eta=G_1\nabla_\theta\eta+G_0\eta$
with $G_1=z/(2(1-z))$, $G_0=(d-1)z/(4d^2(1-z))$.
The product rule now gives the stated cyclic matrix, with basis
change triangular of diagonal $1,2,2$ from the monomials in
$\eta,\nabla_\theta\eta$.

Remove $0,1,1/2,\infty$ from the $t$-line. The projective Weierstrass
cubics lift as smooth proper hypersurfaces over this base since their
discriminants are units there. The relative rigid cohomology with
its Frobenius is overconvergent by the smooth projective direct image
and base change theorem \cite[Theorem~3.1, (3.1.1)--(3.1.2)]{etesse84}.
In its lifted de Rham realization the connection is Gauss--Manin.
In particular on each good residue disc Taylor transport supplies
a full horizontal basis. Lift $w\mapsto w^p$ by the branch
\[
 1-2t^\sharp=(1-2t)^p
 \sqrt{(1-Nw^p)/(1-Nw)^p},
\]
taking the root congruent to $1$. The estimate above ensures
overconvergence and $t^\sharp\equiv t^p\bmod p$.
If $\Xi$ sends rows from $t^\sharp$ to $t$ by the symmetric square
of crystalline pullback, horizontality gives
$\theta\Xi=pA(Nw^p)\Xi-\Xi A(Nw)$. Hence $\Xi^{-1}$ and $F$
obey the same equation. The punctures are distinct modulo $p$.
At the punctures the system is regular singular with $p$-integral
rational exponents, since symmetric squares take pairwise sums,
the cyclic basis adds only integral shifts, and $1/2$ was ordinary
before changing basis. Together with irreducibility and disc
triviality these verify all hypotheses of
\cite[Lemma~2.3.6 and Remark~2.3.7]{ked84}, using the Taylor
isomorphism to change Frobenius lift. We obtain
$F(w)=c_p\Xi^{-1}$ with a single $c_p\in\mathbb Q_p^\times$
before passing to any unramified extension.

For a regular unramified point with arithmetic Frobenius $\sigma$,
put $w^\sigma=4t^\sigma(1-t^\sigma)/N$.
The analytic transport $P(s,u)$ satisfies
$\theta_sP=A(Ns)P$, $P(u,u)=I$.
The cocycle rule changes the target from $t^\sharp$ to
$t^\sigma$, since these points agree modulo $p$ and the map to $w$
is \'etale there. Consequently
\[
 F(w)P(w^p,w^\sigma)=c_p(\operatorname{Sym}^2\Phi)^{-1},
\]
where $\Phi$ is the linearized crystalline map from $t^\sigma$ to
$t$. The logarithmic derivative of $\det P$ is $\operatorname{tr}A$,
so $(\det P(s,u))^2=((1-Nu)/(1-Ns))^3$.
At any regular $t\in\mathbb Z_p$ the determinant squared on the
left is therefore $p^6$. On the right it is $c_p^6/p^6$, since
the elliptic Frobenius has determinant $p$. This proves
$c_p^6=p^{12}$ without choosing a stationary lift.

In what follows $F$ without argument denotes this transported
matrix $F(w)P(w^p,w^\sigma)$. A component subscript means the
coefficient in the cyclic basis at the target.

\begin{proposition}\label{first}
For $d=2,3$ and $p>7$ at every regular point above,
\[
 c_p=p^2,\qquad [e_jF]_0\equiv S_j(z)\pmod{p^3}\quad(0\le j\le2).
\]
\end{proposition}
\begin{proof}
For $X^j$ the coefficient of degree zero in $T_w X^j$ is $S_j$, since $\Phi_r(0)=g_d(r)$. The estimates just proved place degrees one and two in $p\mathcal O$ and $p^2\mathcal O$ and all higher degrees in $p^3\mathcal O$, where $\mathcal O$ is the unramified valuation ring. Since the reduction at $w^p$ is integral and fixes all quadratic polynomials, each row before transport is consequently
\[
 (S_j+O(p^3), O(p), O(p^2)).
\]
This reasoning also gives the coefficient estimate over any unramified ring of integers.

The logarithmic displacement between $w^p$ and $w^\sigma$ belongs to $p\mathcal O$. In the Taylor expansion the first two rows of the connection matrix are $(0,1,0)$ and $(0,0,1)$. Hence in column zero the linear term contributes only from the last position, the quadratic term only from the last two positions. All higher terms have valuation at least $i-v_p(i!)\ge3$ for $i\ge3$ since the differentiated matrices are integral. This proves the assertion on the first column and also shows that the other two columns vanish modulo $p$.

To normalize the scalar, take $t\in\Z_p$ away from $0,1,1/2$ in the residue field. If $a_p$ is the elliptic trace, the trace of $F$ is $(c_p/p^2)(a_p^2-p)$, by taking the inverse square on two roots of product $p$. Modulo $p$, summing the $m_0$th power of the cubic over $\F_p$ gives $a_p$ equal to its Hasse invariant. Thus the first column and Lemma~\ref{hasse} imply
$(c_p/p^2-1)f_d(t)^2\equiv0\bmod p$.
The polynomial $f_d$ modulo $p$ has constant coefficient one and degree at most $m_0<p-3$. Choose a residue outside its zero set and the three excluded ones. The sixth root of unity $c_p/p^2$ is now one modulo $p$, hence one by uniqueness of lifting, since $p>7$.
\end{proof}

\section{Ordinary and supersingular fibres}\label{cmproof}
We give the linear algebra of the comparison. For a short equation $y^2=q^3+Pq+Q$ the pairing of $dq/y$ with $q\,dq/y$ is a nonzero constant independent of $P,Q$. Indeed in a local parameter $s=-q/y$ at infinity the leading terms are $2\,ds$ and $2s^{-2}\,ds$, and the residue of a primitive of the first differential times the second is $4$ up to the common sign convention. For signature two put
\[
 x=t+hX,\qquad y=h^{3/2}Y,\qquad
 E_z\colon Y^2=X(X^2+X+C),\quad C=-\frac{z}{4(1-z)}.
\]
Then $\eta=h^{-1/2}\omega$ for $\omega=dX/Y$. In both signatures we record the connection in short coordinates $q$:
\begin{equation}\label{connection}
\begin{array}{c|cc|cc}
d &q &\eta &u& v\\\hline
2&X+1/3&h^{-1/2}dq/Y&-1/6&1/2\\
3&x+1/12&dq/y&(3-4t)/(12h)&-3/h
\end{array}
\qquad \nabla_\theta\eta=(u+vq)\eta .
\end{equation}
For $d=2$ the short coefficients are $P=C-1/3$, $Q=2/27-C/3$. For $d=3$ they are
\begin{equation}\label{short3}
 P=t/54-1/48,\qquad Q=t^2/2916-t/648+1/864 .
\end{equation}
For verification put $G=q^3+Pq+Q$. Subtracting a multiple of the exact differential $d(J/\sqrt G)$ from the derivative of $dq/\sqrt G$ is equivalent to solving
\[
 -\theta P\, q-\theta Q=2(u_0+vq)G+2J'G-JG'
\]
with $J$ quadratic in $q$. Vanishing of the terms in degrees $4,3,2$ gives $J=-2vq^2+2u_0q-4Pv/3$. The remaining equations are
$4Pu_0-6Qv=-\theta P$ and $6Qu_0+4P^2v/3=-\theta Q$. Substitution gives \eqref{connection} after adding $\theta\log h^{-1/2}=z/(4(1-z))$ to $u_0$ for signature two. This also derives the signature-three coefficients of \cite[\S12.2]{apery}.

\begin{proof}[Proof of Theorem~\ref{A}]
The pairing of $\eta,\nu$ is proportional to $h^{-1}$ by \eqref{connection}, in both cases. The matrix of $\Phi$ between the conjugate basis and this one has determinant $p/R$, since crystalline Frobenius multiplies the pairing by $p$. Endomorphisms extend across good reduction, and relative Frobenius intertwines an endomorphism with its Frobenius conjugate \cite[Chap.~VII]{silver}, \cite[Chap.~II]{silver2}. In particular the eigenvalue on $\eta^\sigma$ of a conjugate CM endomorphism equals the $\sigma$-image of its eigenvalue on $\eta$. On the quadratic CM field $\sigma$ is trivial for split primes and complex conjugation for inert primes. The two eigenspaces of the endomorphism are distinct in characteristic zero, so $\Phi$ preserves their order in the split case and exchanges them in the inert case.

Set $H=\eta^2$, $L_0=\eta\nu$, $J_0=\nu^2$. Inverting the symmetric square and multiplying by $p^2$ sends $L_0$ to $\chi pR L_0^\sigma$, since the product of the two off-diagonal entries of an antidiagonal matrix is the negative of its determinant. As $L_0=e_1/2-\ell e_0$, taking column zero proves \eqref{affine}. Inert reduction is supersingular by the CM reduction theorem \cite[Chap.~II]{silver2}. Lemma~\ref{hasse} then gives $S_0\equiv0\bmod p^2$ and \eqref{affine} gives the asserted divisibility for $S_1$.

At a split prime, $\psi$ maps the two CM lines to their respective lines on pullback. Indeed it identifies the two endomorphism algebras by conjugation, and the pullback of the differential is nonzero. The reduction of $\psi$ after relative Frobenius has degree $mp$ and kills differentials. Its action on the first line is $c_*$ times the eigenvalue between the holomorphic lines of $\Phi$. This action has positive valuation by reduction, since $\eta$ generates the integral holomorphic line and the map reduces to zero there. The characteristic polynomial agrees with that on the special fibre by smooth proper base change and functoriality. Its roots have product $mp$ and are integral. The first root belongs to the unramified field, so its positive valuation is at least one, and the other root $\lambda$ is a unit. The first factor of $\Phi$ is therefore $mp/(c_*\lambda)$. It follows that $HF=M H^\sigma$, proving \eqref{ordinary}, and the determinant calculation gives $J_0F=(p^2R^2/M)J_0^\sigma$.

Finally $\nabla_\theta^2\eta=G_1\nabla_\theta\eta+G_0\eta$, so
\[
 e_2=A_0H+B_0L_0+2J_0,\qquad [2J_0]_0=B_0\ell-A_0.
\]
Applying $F$ to this identity and reading column zero proves \eqref{second}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{poly}]
For $a_k=g_d(k)/N_d^k$ one has $(k+1)^3a_{k+1}=P_d(k)a_k$. Summing the identity multiplied by $(k+1)^r z^{k+1}$ from $k=0$ to $p-1$ gives
\[
 S_{r+3}+p^{r+3}a_p z^p=z\sum_{k=0}^{p-1}(k+1)^rP_d(k)a_kz^k.
\]
The omitted coefficient $a_p$ is integral because its denominator is a power of $N_d$. The polynomial on the right is monic of degree $r+3$, so isolation of the top term gives \eqref{poly3}. The unit $1-z$ permits successive division without losing a digit.
\end{proof}

\section{Exact isogenies and the complementary line}\label{isogenies}
For two short models with coefficients $(P,Q)$ and $(P',Q')$ and a scale $c$ consider coprime monic polynomials $N,B_*$ of degrees $n,n-1$, with $W=N/B_*=q+O(q^{-1})$. Use primes on polynomials for differentiation. The identity
\begin{equation}\label{certificate}
 (q^3+Pq+Q)(N'B_*-NB_*')^2=
 B_*(N^3+c^4P'NB_*^2+c^6Q'B_*^3)
\end{equation}
gives an isogeny $(q,Y)\mapsto(W/c^2,W'Y/c^3)$ with differential multiplier $c$. Indeed it extends as a map of smooth projective curves fixing infinity, hence is a homomorphism, and comparison with the degree-two abscissa maps gives degree $n$. In what follows the symbol $Y$ denotes the ordinate on either short model.

\begin{lemma}[Finite algebraic certificates]\label{cert}
Every model $E_z$ in \eqref{cases} has an endomorphism with differential $\alpha=\sqrt{-n}$ and the complementary line specified by the displayed $\ell$. For signature three use $t=(1+\sqrt5)/2$ when $d_0=5$ and $t=(2+\sqrt2)/4$ when $d_0=2$. The latter two curves have the following maps.
\begin{enumerate}
\item There are maps to the partner at $1-t$ with $(n,c)=(3,\sqrt{-3})$ and $(d_0,\sqrt{d_0})$. The first kills $T_t=(0,t/54)$ in the original coordinates and the second takes it to $\ep T_{1-t}$, where $\ep=-1,+1$ for $d_0=5,2$, respectively.
\item For $\alpha=\sqrt{-3}\sqrt{d_0}$ the endomorphism of degree $3d_0$ has
\[
 \ell=-2/15\quad(d_0=5),\qquad \ell=-1/12\quad(d_0=2).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Here is the finite computation in full algorithmic form. It implements the construction of \cite[(M2)]{apery}, with a separate target for the partner maps. For a self-map put $(P',Q')=(P,Q)$ and $c^2=-n$. For the partners take \eqref{short3} at $1-t$. In every case $P,Q,U=c^4P',V=c^6Q'$ belong to the quadratic parameter field.

For a field variable $s$ form $H=sW(1/s)$ with $H_0=1$, $H_1=0$. For $j=2,\ldots,2n-1$ put $H_{<j}=\sum_{i<j}H_i s^i$. Compute
\[
 H_j=\frac{[s^j]}{2j+1}
 \left((1+Ps^2+Qs^3)(H_{<j}-sH_{<j}')^2
          -H_{<j}^3-Us^2H_{<j}-Vs^3\right).
\]
Indeed the extra coefficient on replacing $H_{<j}$ by $H_{<j}+H_js^j$ is $-(2j+1)H_j$. Solve the square system
\[
 \sum_{i=1}^{n-1} b_i H_{j-i}=-H_j\qquad(n<j<2n).
\]
With $b_0=1$, set $B_*=\sum_{i=0}^{n-1}b_i q^{n-1-i}$ and
$N=\sum_{j=0}^n q^{n-j}\sum_{i=0}^{\min(j,n-1)} b_i H_{j-i}$.
The remaining checks are exact polynomial operations. For clarity, the following is pseudocode over the rationals. A pair $(a,b)$ represents $a+bD$, with $D^2=\delta$.
\begin{quote}\small
For each of the twelve rows in \eqref{cases}, then each $d_0$ and each of its three maps, replace each scalar $(a,b)$ in the system by the matrix
$\left(\begin{smallmatrix}a&\delta b\\ b&a\end{smallmatrix}\right)$.
Here $\delta=A^2-4B$ in the table and $\delta=d_0$ in signature three. Solve on the pairs of coordinates. Check full rank $2n-2$ and zero in every coefficient of the difference of the two sides of \eqref{certificate}. For a self-map return $-b_1$. For the degree-three partner check $B_*=(q-1/12)^2$. For the other partner check
\[
 W(1/12)=d_0/12,\qquad W'(1/12)t=\ep\, (1-t)(\sqrt{d_0})^3 .
\]
\end{quote}
The ranks are full and the differences vanish for all eighteen maps. A common factor of $N,B_*$ would contradict uniqueness of the solution, since after cancellation one could insert different monic factors of the same degree without altering the expansion. Thus this also verifies coprimality. The displayed partner checks give the required images of the marked point. Its tangent $y=(x+t/27)/2$ has triple contact, proving its order is three.

For the self-map let $\rho=-b_1$. This is the sum of the abscissas of nonidentity kernel points. Each opposite pair gives a double pole of $W$ in the abscissa, each point of order two a simple pole. The normalized quotient has abscissa $W$ by uniqueness on short models and V\'elu's formula \cite{velu}. Summing translates in cohomology therefore gives $[W\eta]=[(nq-\rho)\eta]$, since translation acts trivially on first cohomology. The pullback of $q\eta$ is $(nq-\rho)\eta/\alpha$ in cohomology. Consequently the coefficient making $(u-\ell+vq)\eta$ an eigenvector with eigenvalue $-\alpha$ is
\[
 \ell=u+\frac{v\rho}{2n}.
\]
The returned values give the last coefficient column of \eqref{cases} and the two values above, by \eqref{connection}. The same checks apply at the conjugate arguments by conjugating all coefficients. The maps are defined over extensions obtained by adjoining the displayed square roots. At the regular primes under consideration these are unramified since the radicands are units. Good reduction extends the maps independently of any chosen denominators in their rational presentations.
\end{proof}

\section{The marked point and the sign in signature three}\label{three}
We will repeatedly use the following norm argument. At an ordinary reduction the rational endomorphism algebra over the algebraic closure is an imaginary quadratic field \cite[Chap.~V]{silver}. The CM field embeds into it by specialization, hence they coincide. Suppose the return endomorphism has norm $mp$, with $m=1$ or a prime ramified in this field and $p$ split. In the maximal order the ideal of an element of norm $mp$ is the product of the unique prime of norm $m$ (omitted if $m=1$) with one of the two primes of norm $p$. Thus a displayed element of that norm determines the actual one up to conjugation and units. Throughout the examples the units are $\{\pm1\}$ except in the Gaussian case, treated in Section~\ref{quartic}. The eigenvalue on the holomorphic line vanishes modulo $p$ and selects the prime above $p$. If $u$ is the trace, then
\begin{equation}\label{norm}
 \lambda^2\equiv u^2-2mp-\frac{m^2p^2}{u^2}\pmod{p^3},
\end{equation}
since $\lambda^2+(mp/\lambda)^2=u^2-2mp$ and $\lambda\equiv u\bmod p$. In particular the square is independent of the remaining sign.

\begin{proof}[Proof of Theorem~\ref{B} for $p>7$]
Put $t$ as in Lemma~\ref{cert} and $f=f_3$. Then $z=-4$ or $1/2$ respectively, so both units required in Theorem~\ref{A} are present. For the two rows the Binet roots divided by $1$ or $4$, respectively, are $t$ and $1-t$. Thus taking sum and difference of $f(t),f(1-t)$ gives $V,U$, the difference being divided by $\sqrt5$ or $2\sqrt2$. The same applies to $t f'(t)$ for the moments.

The representations in the theorem imply splitting in $\Q(\sqrt{-3d_0})$. In the first case, modulo $3$ and $d_0$ for $d_0=5$, or modulo $24$ for $d_0=2$, one finds
$p\equiv1,4\bmod15$ or $p\equiv1,7\bmod24$, respectively. Thus $t^\sigma=t$. Frobenius has trace $\pm2x$ by the norm argument. It fixes $T_t$ of order three, so the trace is $p+1\equiv2\bmod3$ by the characteristic polynomial on three-torsion. This selects $2x$ because $x\equiv1\bmod3$. Lemma~\ref{hasse} fixes $f(t)\equiv 2x\bmod p$. By \eqref{ordinary}, \eqref{norm} and the square identity,
\[
 f(t)^2\equiv4x^2-2p\pmod{p^2},\qquad
 f(t)\equiv2x-\frac{p}{2x}\pmod{p^2}.
\]
Both signs are identical at the partner because its marked point is also rational.

For $p=3a_0^2+d_0b_0^2$ the corresponding classes are $2,8\bmod15$ or $5,11\bmod24$. Thus $t^\sigma=1-t$. Let $\psi$ be the degree-three isogeny from the partner to the original curve with differential $c=\sqrt{-3}$, and $\tau$ the degree-$d_0$ map in the opposite direction with differential $\sqrt{d_0}$. Then $\psi\tau$ acts by $\alpha=\sqrt{-3}\sqrt{d_0}$, since the differential representation is injective in characteristic zero. By the norm argument with $m=3$, the composition of $\psi$ with relative Frobenius has the form $3a'+b'\alpha$, where $a'=\pm a_0$, $b'=\pm b_0$. We identify the endomorphism algebra with the CM field using the differential embedding on the lift. On reduction,
\[
 F_{\rm rel}=a'\widehat\psi+b'\tau .
\]
Indeed left composition by $\psi$ gives the same endomorphism on both sides, and a map into a finite kernel is zero. The degree-three map in the opposite direction with the same differential $c$ is $-\widehat\psi$ because $3/c=-c$. It kills $T_t$. As $F_{\rm rel}(T_t)=T_{1-t}$, it follows that $b'\ep\equiv1\bmod3$ and $b'=\ep b_0$.

On the differential line $3a'+b'\alpha\equiv0\bmod p$, so $\lambda\equiv-2b'\alpha\bmod p$. On the quotient by the differential line the pullback of $\psi$ has multiplier $3/c=-c$ by the pairing and the use of the dual bases. That of relative Frobenius is the Hasse invariant $f(t)$ by Cartier duality. Explicitly the latter formula uses the bases dual to $dx/y$ in $H^1(\mathcal O)$, so no rescaling of the differential occurs. Consequently $-cf(t)\equiv-2b'\alpha\bmod p$. Theorem~\ref{A} now gives
\[
 f(t)^2\equiv-\lambda^2/3\equiv4d_0b_0^2-2p\pmod{p^2},
 \qquad f(t)\equiv2\ep b_0\sqrt{d_0}
             -\frac{p}{2\ep b_0\sqrt{d_0}}\pmod{p^2}.
\]
Here \eqref{norm} used trace $6a'$ and $p=3a_0^2+d_0 b_0^2$. Both cases lift a nonzero root, so the lift is unique.

To determine the first moments, differentiate the polynomial congruence in Lemma~\ref{hasse} and apply \eqref{affine}. Since $\ell$ is rational, this gives
\[
 t f'(t)\equiv\ell\,\frac{1-2t}{1-t}
           \left(f(t)-\frac{Rp}{f(t)}\right)\pmod{p^2}.
\]
For $H(t)=(1-2t)/(1-t)$ the sum and difference of $H(t),H(1-t)$ are $5,\sqrt5$ for $d_0=5$ and $-4,-4\sqrt2$ for $d_0=2$. At fixed arguments $R=1$ and the parenthesis is $2x-p/x$ on both sheets. At switched arguments $R=-1$ and the parenthesis is $2\ep b_0\sqrt{d_0}$, changing sign between sheets. Applying the two Binet operations gives precisely the two tables of Theorem~\ref{B}.
\end{proof}

\subsection*{Higher Lucas weights in signature three}
In the notation of Theorem~\ref{B}, define
\[
 f_j^*(t)=\sum_{k<p} k^j\binom{2k}k\binom{3k}k(t/27)^k .
\]
Then $f_0^*=f$ and $f_1^*=tf'(t)$. The consecutive coefficient ratio, now with numerator $Q_3(X)=(X+1/3)(X+2/3)$ and denominator $(X+1)^2$, gives for $r\ge0$
\[
 (1-t) f_{r+2}^*(t)\equiv t\sum_{j=0}^{r+1}
 \bigl([X^j](X+1)^r Q_3(X)\bigr)f_j^*(t)\pmod{p^2}.
\]
Indeed the boundary term is $p^{r+2}\binom{2p}p\binom{3p}p(t/27)^p$. Both $t$ and $1-t$ are units throughout the ranges of the theorem. The two sign evaluations and the derivative formula thus determine all these weights at both arguments for $p>7$. For $p=5,7$ in the second row the initial tuples $(U,V,U_1,V_1)$ are respectively $(7,0,17,18)\bmod25$ and $(0,46,40,31)\bmod49$. These determine the two initial values at each argument by sum and difference.

\section{Binomial cubes and reciprocal arguments}\label{cubes}
From now on let $p>7$ be outside the odd prime divisors of $nD^2$ and the last column of \eqref{cases}. We dispose of the finite omissions in Section~\ref{small}. As $a\bar a=B$ has no odd prime factors here, $z$ is a unit. Lemma~\ref{cert} supplies the CM endomorphism with differential $\sqrt{-n}$. The denominators of $\ell$ are units after these exclusions. Binet's formula gives
\begin{equation}\label{binet}
 (U,V)=\left(\frac{S_0(z)-S_0(\bar z)}{D}, S_0(z)+S_0(\bar z)\right)
\end{equation}
and the same with $S_1$ for $(U_1,V_1)$. Hence all inert cancellations follow from Theorem~\ref{A}. We evaluate the additional inert terms for row 89 in Section~\ref{equalj}.

On the models $E_z$ in Section~\ref{cmproof} write $c$ for the differential multiplier on $\omega$ of a degree-$m$ map from $E_{z^\sigma}$ to $E_z$. The multiplier on the Legendre differential is $c_*=c\sqrt{R}$ by \eqref{connection}, up to a sign from the choice of the square root. Thus
\begin{equation}\label{M}
 M=R c^2\lambda^2/m^2 .
\end{equation}
For fixed arguments take $m=c=1$. For reciprocal arguments $z^\sigma=1/z$ take $m=2,c^2=-2$. In fact the quotient by $(0,0)$ on $E_{z^\sigma}$ has coordinates
\[
 X'=X+1+C^\sigma/X,\qquad Y'=Y(1-C^\sigma/X^2).
\]
Substitution gives $Y'^2=X'(X'^2-2X'+1-4C^\sigma)$ and $dX'/Y'=dX/Y$. Since $1-4C^\sigma=4C$, division by $c^2,c^3$ takes this curve to $E_z$ with claimed multiplier.

\subsection*{Fixed arguments of positive base}
Consider \eqref{cases} with $n=5,13,37,25$ and a representation $p=x^2+ny^2$. For $n=5,13,37$ quadratic reciprocity gives $\leg{D^2}p=1$. The same holds for $n=25$ since $p$ is a square modulo five. In these rows $R=\pm1$ is one precisely when all the two-torsion of $E_z$ is rational modulo $p$. Indeed the two other abscissas have discriminant $1-4C=1/(1-z)$. Rationality is equivalent to $\pi-1\in 2\operatorname{End}(E_z\bmod p)$ for Frobenius $\pi$, since any map killing the full two-torsion factors through multiplication by two.

The orders $\Z[\sqrt{-n}]$ are maximal for $n=5,13,37$. For $n=25$ the order in the reduction is exactly $\Z[5i]$ with $i^2=-1$. Otherwise it contains $i$, so the endomorphism $5i$ kills all five-torsion on reduction. The specialization isomorphism on five-torsion then gives the same divisibility on the lift. Division by five would give an automorphism with differential $i$, impossible since $j=64(4-z)^3/z^2\ne1728$ by substitution. Thus in all four cases the Frobenius element is $\pm x\pm y\sqrt{-n}$, using the norm argument and, in the Gaussian case, exclusion of associates with nonintegral coefficient of $5i$. The condition modulo two is exactly $2\mid y$. This proves $R=(-1)^y$.

The square $\lambda^2$ is the same for both sheet values since it is determined by the trace squared and the unit condition, and is $L\bmod p^2$ by \eqref{norm}. Hence \eqref{M} gives cancellation modulo $p^3$ and $V\equiv2(-1)^yL\bmod p^2$. For rows 86 and 88, \eqref{affine} gives $S_1\equiv2\ell(-1)^y(L-p)\bmod p^2$. Taking the difference divided by $D$ and the sum proves the stated moments. For $p\equiv1\bmod4$ the two-square representation exists. If also $\leg p5=1$, exactly one coordinate is divisible by five, since the sum of two nonzero squares modulo five is $0,2$ or $3$. This gives the required representation with $n=25$. In row 88 the odd coordinate $X$ in $p=X^2+4Y^2$ has $4X^2-2p=(-1)^y L$ because it is either $|x|$ or $5|y|$. This accounts for the two alternative forms in \cite[Conjecture~88]{sun}.

\subsection*{Negative-base reciprocal pairs}
For rows 87, 90, 91, 93 and 95 put $g=a^{r/2}$, $H=a^{r/4}$,
$T=g+1/g$, $J=(g-1/g)/D$, $M_0=H\bar H$. Here $\bar g=1/g$, $z=-g^2$ and $h=H\sqrt T$ is an allowed choice. Direct powering gives
\[
\begin{array}{c|rrr|cc}
 &T&J&M_0&\leg Tp\ \text{fixed}&\leg Tp\ \text{switched}\\ \hline
87&18&8&-1&e&-e\\
90&6&2&-1&e&e\\
91&198&70&-1&e&e\\
93&19602&3640&-1&e&-e\\
95&98&10&1&e&e
\end{array}
\]
For the character columns, in rows 87 and 93 the square class of $T$ is $2$, and $\leg{-2}p$ is $+1,-1$ in the respective branches since $\chi=1$. In rows 90, 91, 95 the square class of $T$ equals that of $n$, giving $e$. These rules follow directly from $D^2=5,8,8,29,96$ in the five rows. For $D^2=96$ the fixed and switched classes among $p\equiv1,3\bmod8$ are respectively $1,19$ and $11,17$ modulo $24$. In fixed rows $R=e$ and the norm-$p$ element has trace squared $4x^2$. Equations \eqref{norm} and \eqref{M} give part (b) in these classes, with $e=(-1)^y$ when the coefficient of $y^2$ is $2\bmod4$.

For a switch, $R=M_0\leg Tp/g$ since $\bar H/H=M_0/g$. Thus
\[
 (U,V)\equiv M_0\leg Tp(J,-T)\lambda^2/2\pmod{p^3}.
\]
Here the norm is $2p$ and the prime two is ramified. In the first four rows use $2x+y\sqrt{-n}$, of trace $4x$. In row 95 use $2y+x\sqrt{-2}$ of trace $4y$. By \eqref{norm}, $\lambda^2/2$ reduces modulo $p^2$ to $2(4x^2-p)$ and $-2(2x^2-p)$ respectively. Substitution gives the five coefficient pairs in (b).

\section{The quartic sign in row 88}\label{quartic}
Take $p=x^2+Y^2$ with $x$ odd, $Y$ even and $\leg p5=-1$. Then $Y\equiv\pm x\bmod5$, since the two nonzero squares modulo five are opposite and $p$ is a nonsquare. Write
\[
 g=a^{12}=161+72D,\qquad h=a^6\sqrt{-144D},\qquad
 R=\iota/g,\qquad \iota^2=-1 .
\]
Indeed $g-g^{-1}=144D$ and $\sigma D=-D$. Reduction gives
$\iota\equiv(-144D)^{(p-1)/2}=5^{(p-1)/4}\bmod p$, since $p\equiv1\bmod4$.

Choose the sign of $Y$ so $\beta=x+iY$ is a unit at the chosen place. The Gaussian integer $\lambda$ of norm $2p$ must be in $\Z[5i]$ by the order argument of Section~\ref{cubes}. Its possibilities are
$\pm(1+s i)\beta$ with $s=\pm1$ determined by $Y+sx\equiv0\bmod5$. We claim $\iota=si$. Choose the overall sign so that $\bar\beta$ is primary, temporarily using a bar for Gaussian conjugation. By quartic reciprocity \cite[Chap.~9]{ireland}, the signs from the two primary factors $-1\pm2i$ of $5$ cancel and
\[
 (5/\bar\beta)_4=(\bar\beta/5)_4.
\]
Here the symbol at a Gaussian prime of norm $q$ is the fourth root of unity lifting the $(q-1)/4$ power of the numerator modulo that prime. Modulo $-1+2i$ we have $i=-2$. The two factors on the right reduce there to $x+2Y$ and $(x-2Y)^{-1}$, the latter because conjugation inverts fourth roots. Their product is
$(1-2s)/(1+2s)=-2s\bmod5$. This is the reduction of $si$. The left side at $\bar\beta$ reduces to $5^{(p-1)/4}$. Uniqueness of lifts proves the claim.

Now $\lambda^2=2si\beta^2$, so \eqref{M} gives $M=\beta^2/g$. The same argument at the partner gives $\beta^2 g$, since the unit square $\beta^2$ is determined by $4x^2$ and $p$. Therefore $(U,V)\equiv(-144,322)(4x^2-2p)\bmod p^2$. Using $g^{-1}=161-72D$ in
\[
 S_1\equiv 8x^2(-1/8-D/24)(161-72D)\pmod p
\]
gives $3U_1\equiv110x^2$ and $V_1\equiv-82x^2\bmod p$. This completes part (a) at regular primes. In particular the factor multiplying $8x^2-4p$ in the odd-coordinate formula is $161$ here and $1$ in the fixed case, namely $81-80\leg p5$.

\section{Three pairs with equal invariants}\label{equalj}
For rows 96 and 97, every odd prime split in $\mathbb Q(\sqrt{-7})$
does admit the representation $p=x^2+7y^2$. Indeed the full order
$\mathbb Z[(1+\sqrt{-7})/2]$ is norm Euclidean. In the complex plane
subtract a lattice vector by rounding the imaginary coordinate to a
multiple of $\sqrt7/2$, then the remaining real coordinate to an
integer. The squared distance is at most $7/16+1/4<1$.
A generator of a prime above $p$ therefore has norm $p$, and its
coordinates cannot both be odd halves since the norm of such an
element is even, by reduction of the numerator modulo eight.

For row 96 the choice $h=3a/8$ satisfies $h^2=1-z$, using $a^2=5a-8$. When $\chi=1$ both parameters and $h$ are fixed. Let $L_*=\lambda^2$ be the square of the unit root of norm-$p$ Frobenius. Its trace squared is $4x^2$ using the representation $p=x^2+7y^2$. Therefore $S_0\equiv L_*$ and $S_1\equiv 2\ell(L_*-p)\bmod p^3$. Formula \eqref{binet} gives the first row of part (d) since $L_*\equiv L\bmod p^2$.

For rows 89 and 97 the two $j$-invariants in a pair are equal, respectively $8000$ and $16581375$. We use the short equation from Section~\ref{cmproof}. The necessary identities, in the quadratic field before reduction, are
\[
\begin{array}{c|c|c|c}
 &h&R\text{ on a switch}&R c^2\text{ on a switch}\\ \hline
89&5+2D&(5-2D)/(5+2D)&3-D\\
97&255+16D&(255-16D)/(255+16D)&-127+8D .
\end{array}
\]
Indeed substitution gives $h^2=1-z$ and the displayed $Rc^2$ using $c^2=\bar QP/(Q\bar P)$. As $P^3\bar Q^2=Q^2\bar P^3$ and $P,Q\ne0$ in characteristic zero, this scale satisfies $c^4=\bar P/P$ and $c^6=\bar Q/Q$. Thus it gives a degree-one map from the conjugate short model. The two entries in the last column have norm one and are algebraic integers. Hence $c$ is a unit at the regular primes, even when the displayed quotient for $c^2$ cannot be evaluated directly in the residue field. For a fixed argument $R=c=1$.

For $\chi=1$ the norm element for the composition in \eqref{M} has trace squared $4x^2$ with the representations in (c) and (d). Denote the square of its unit root again by $L_*$. Applying \eqref{binet} to $Rc^2 L_*$ and to $2\ell Rc^2L_*-2pR\ell^\sigma$ gives, modulo $p^3$,
\[
\begin{array}{c|rr|cc}
 &U&V&U_1&V_1\\\hline
89,\ \mathrm{fixed}&0&2L_*&(p-L_*)/14&4(p-L_*)/7\\
89,\ \mathrm{switched}&-2L_*&6L_*&(5L_*+31p)/14&(-8L_*-44p)/7\\
97,\ \mathrm{fixed}&0&2L_*&8(p-L_*)/399&32(p-L_*)/57\\
97,\ \mathrm{switched}&16L_*&-254L_*&
 \frac{-6984L_*-50248p}{3591}&\frac{5280L_*+37984p}{171}
\end{array}
\]
For instance, in switched row 89 the product $2\ell(3-D)$ is $-4/7+5D/28$ and $-2R\bar\ell=-22/7+31D/28$. This gives the two entries by taking twice the constant or twice the coefficient of $D$. In both rows fixed means $e=1$ for split primes, since $D^2$ is $8$ or $36\cdot7$. Substituting $L_*\equiv4x^2-2p\bmod p^2$ proves the displayed evaluations of precision two. In switched row 97, $y$ must be odd by reduction modulo four, so $16L=(-1)^y32(p-2x^2)$. In row 89 the three linear combinations of precision three eliminate $L_*$ exactly. They leave $4p,-132p,62p$, respectively.

For inert row 89 the term $2\ell S_0$ vanishes modulo $p^2$. Hence the terms in $p$ in the last two columns for that row change sign. This gives
\[
 (14U_1,7V_1)\equiv
 \begin{cases}(-p,-4p)&p\equiv7\bmod8,\\
 (-31p,44p)&p\equiv5\bmod8
 \end{cases}
 \pmod{p^2}.
\]
These are exactly the two affine evaluations since $V\equiv0\bmod p^2$. This finishes the regular cases of Corollary~\ref{C}.

\section{Small primes and exceptional parameters}\label{small}
The odd primes excluded from the general proof are contained in
\[
 \mathcal P=\{3,5,7,11,13,19,29,37\}.
\]
Indeed the norm column of \eqref{cases} results from
$1-64(a^r+\bar a^r)/b+64^2B^r/b^2$. Add the odd factors of $nD^2$ and primes below eight. For Theorem~\ref{B}, $z(1-z)=-20$ or $1/4$ and $n=3d_0$, so no further prime is needed.

Here is a finite verification for this set, with the exact recurrence to reproduce it. For each admissible row and prime, start with $(u,u',v,v')=(0,1,2,A)$ and four zero accumulators. For $k=0,\ldots,p-1$ add $b_k b^{-k}(u,v,ku,kv)$ modulo $p^3$, then apply
\[
 (u,u',v,v')\longmapsto (u',Au'-Bu,v',Av'-Bv)
\]
exactly $r$ times. Compute binomials in the integers. Test the displayed congruences by multiplying each difference by its unit denominator and taking the remainder at the indicated power. For a representation $p=ax^2+by^2$ enumerate positive $x\le\lfloor\sqrt{p/a}\rfloor$ with $(p-ax^2)/b$ an integer square, selecting the sign required in Theorem~\ref{B}. In row 88 also take the odd coordinate from the sum of two squares. These instructions give the following numbers of scalar tests, all with remainder zero. The table includes regular instances at these primes as additional checks.
\[
\begin{array}{c|rrrrrrrrrrrrr}
p\backslash\text{No.}&85&86&87&88&89&90&91&92&93&94&95&96&97\\\hline
3 &0&0&2&3&5&0&2&2&2&2&0&2&0\\
5 &3&0&0&0&4&2&2&2&2&2&2&4&4\\
7 &3&0&2&4&4&2&2&0&2&2&2&1&0\\
11&3&3&2&4&5&2&0&0&2&2&2&4&4\\
13&0&3&2&4&4&2&2&0&2&2&2&4&4\\
19&3&3&2&4&5&2&2&0&2&0&2&4&2\\
29&3&3&2&4&4&2&2&2&0&2&2&4&4\\
37&0&3&2&4&4&2&2&2&2&0&2&4&4
\end{array}
\]
For example in row 89 at $3$ the four accumulators modulo $27$ are $(22,15,22,13)$, so $21V_1+4V=333\equiv-132\cdot3\bmod27$ and $28U_1+5U=726\equiv62\cdot3\bmod27$. Row 96 at $7$ gives $U=294\bmod343$, divisible by $49$. The exclusion at $19$ in row 97 is essential for the moments. Here $(U,V,U_1,V_1)\equiv(6137,1083,3131,6082)\bmod6859$. The first two entries vanish modulo $361$, whereas neither of the last two vanishes modulo $19$. These computations complete the proofs of Theorem~\ref{B} and Corollary~\ref{C}.

\section{Scope and reproducibility}
For example, take row 87 and $p=11=1^2+10\cdot1^2$. Both parameters are fixed and $e=-1$. The table gives $U\equiv0\bmod1331$ and $V\equiv36\bmod121$. Summing directly in \eqref{outputs} gives $0$ and $762$ modulo $1331$, respectively, in agreement with the extended cancellation.

The coefficient of the quadratic weight in \eqref{second} uses the second eigenline. Omitting its contribution would in general change the answer modulo $p^3$. For an inert fibre the first and last lines are exchanged, so the unit $M$ in \eqref{second} is unavailable. The formulas for singular parameters and small primes here are confined to the displayed applications. No extension to arbitrary singular fibres or to higher truncation lengths is implied.

\subsection*{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The two accompanying scripts use Python 3.12, SymPy 1.14 and python-flint 0.9. They require no network access or random input. Execute them with assertions enabled in the same directory.
\begin{verbatim}
python -B V_certificates.py
python -B V_residues.py 251
\end{verbatim}
The first script verifies the eighteen polynomial identities and the images of the marked points in Lemma~\ref{cert}. The linear systems are solved in rational arithmetic, including the $114$ by $114$ system of row 93. The second computes the Lucas recurrences independently of those maps. It also evaluates all three moments at ordinary parameters in the algebra $(\Z/p^3\Z)[D]/(D^2-\delta)$ with $\delta=A^2-4B$. In switched row 88 it lifts the root of $-1$ by one Newton step to precision two, sufficient because it occurs with a factor $p$ in the mixed term. For odd primes through $251$ the tests comprise $1779$ scalar Lucas checks and $738$ checks of the three initial ordinary moments in the quadratic algebra. The same parameters give $1476$ further checks at degrees three through eight using \eqref{poly3}. Only the algebraic certificates and the exceptional-prime computations enter the proof. These scripts run on the CPU.

\paragraph{Independent finite check.}
The accompanying \href{https://github.com/sapinedamo/supercongruences-atlas/tree/main/tools/period_jets}{CUDA and Python programs} check the two binomial and twelve central-cube parameter rows, including the congruences for all four Lucas sums where asserted.
Compile \path{jets84.cu} with NVCC and run
\path{python jets84.py --portable ./jets84} with assertions enabled.
The recorded run used an RTX 3050 Laptop GPU, with the PrimeLabCUDA
2.0.0 sieve checked by trial division. It covered the $5{,}131$
primes from 5 through $49{,}999$. Direct integer binomial sums
independently checked the output through 251. The common receipt
\path{jets84.json} records the ranges, counts and SHA-256 checksum.
These finite tests do not prove the comparison or any uniform claim.

\subsection*{Provenance}
ChatGPT and Codex assisted with the argument, manuscript preparation and exact computational checks. The draft awaits human verification of the mathematics, references and attribution. The results have not been formally verified.

\end{document}